\documentclass[11pt]{article}

\pdftrailerid{}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,verbatim}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Shallower sorting networks for 35, 36, 45, and 49 inputs},pdfauthor={},
  pdfcreator={},pdfproducer={},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\definecolor{ink}{rgb}{.07,.15,.22}
\newcommand{\head}[1]{\par\medskip\noindent\textit{#1}\enspace}
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\oldlist}[2]{\href{https://github.com/bertdobbelaere/SorterHunter/blob/#1/sorting_networks_extended.html}{\texttt{#2}}}
\title{Shallower sorting networks for 35, 36, 45, and 49 inputs}
\author{}
\date{\vspace{-1.5em}December 2026}

\begin{document}
\maketitle
\begin{abstract}
We give 15-layer sorting networks on 35 and 36 wires, a 17-layer network
on 45 wires and an 18-layer network on 49 wires. Each saves one layer
relative to the corresponding entry of Dobbelaere's December 2026 table.
The first three networks keep groups of wires independent through the
first four or five layers. The fourth starts merging four columns while
their sorters are still running. We give all the layers and a short
program that checks every Boolean input symbolically. A second
verification enumerates reachable states.
\end{abstract}

\section{Introduction}\label{sec:intro}
How many rounds of disjoint comparisons suffice to sort a given number
of keys? Number the wires $0,\ldots,n-1$. A comparator $(i,j)$ with
$0\le i<j<n$ sends the smaller key to $i$ and the larger to $j$.
A \emph{layer} is a matching of such pairs. Unused wires retain their keys.
A network fixes the sequence of layers before seeing the input. Its
\emph{depth} is the number of layers and its \emph{size} is the total
number of comparators. Let $D(n)$ be the least depth needed to sort
$n$ wires without a size limit.

\begin{theorem}\label{thm:main}
For each row of Table~\ref{tab:main}, the indicated list consists of
legal layers of the stated depth and size. For every linearly ordered
set $X$ and every input in $X^n$, the output is a nondecreasing
permutation of the input. Consequently
\[
 D(35)\le 15,\qquad D(36)\le 15,\qquad D(45)\le 17,\qquad D(49)\le 18.
\]
\end{theorem}

\begin{table}[ht]
\centering
\setlength{\tabcolsep}{8pt}
\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}crrcrrcc@{}}
\toprule
&\multicolumn{2}{c}{December 2026~\cite{List26}}&&
 \multicolumn{2}{c}{This paper}&&\\
\cmidrule(lr){2-3}\cmidrule(lr){5-6}
Wires & Depth & Size && Depth & Size & Extra gates & List \\
\midrule
35 & 16 & 220 && 15 & 234 & $+14$ & \ref{net:35} \\
36 & 16 & 228 && 15 & 243 & $+15$ & \ref{net:36} \\
45 & 18 & 324 && 17 & 343 & $+19$ & \ref{net:45} \\
49 & 19 & 365 && 18 & 387 & $+22$ & \ref{net:49} \\
\bottomrule
\end{tabular}
\caption{For each width we compare with the shallowest listed network.
Sizes count comparators. The last column points to the appendices.}
\label{tab:main}
\end{table}

Section~\ref{sec:check} proves the theorem by a uniform finite computation.
Sections~\ref{sec:groups}--\ref{sec:merge} explain the constructions and
give an independent check. Section~\ref{sec:history} describes their origins.
Section~\ref{sec:replay} gives replay instructions. The bounds leave
optimality open.

\clearpage
\section{A uniform check of the four networks}\label{sec:check}

The proof uses only the printed layers and the program in
Appendix~\ref{app:code}. The order on Boolean keys is $0<1$.

\begin{lemma}[Zero--one principle, {\cite[\S5.3.4]{Knuth}}]\label{lem:01}
A legal network sorts over every linear order if it sorts all Boolean inputs.
\end{lemma}
\begin{proof}
Each comparator either preserves its pair or exchanges it. Thus every
layer, and hence the whole network, preserves the input multiset, including
multiplicities. Suppose an output has $u$ to the left of $v$ with $u>v$.
The map $x\mapsto\mathbf 1[x>v]$ is monotone and so commutes with minimum
and maximum. Applying it to the input gives a Boolean output with a one
to the left of a zero, a contradiction.
\end{proof}

\head{Symbolic evaluation.}
We use ordered binary decision diagrams~\cite{Bryant}. A wire carries a
node identifier. Identifiers 0 and 1 denote the constant functions. A
triple $(i,L,H)$ queries the input at rank $i$ in a fixed variable order
and follows $L$ for zero and $H$ for one. Along a path, ranks strictly
increase. The function \file{node} returns $L$ if $L=H$ and otherwise
reuses or allocates an identifier for the triple. Hence equality of
identifiers implies equality of functions. This direction alone suffices.

Initially each wire queries its own input. We use wire order except at
width 45, where the permutation in Appendix~\ref{app:code} groups the two
parts of the prefix. The program checks the permutation. For a comparator,
\file{compare} returns the conjunction and disjunction of its arguments.
Indeed the constant and equal cases are immediate. Otherwise split on
the smaller of the two root ranks. An argument with a larger rank stays
unchanged on both branches. Each recursive call now has larger minimum
rank, and joining the two results proves the claim by induction.
Exchanging argument identifiers for caching is valid by commutativity.

\head{Expected outputs.}
Let $T_{i,k}$ indicate at least $k$ ones among the variables of ranks
$i,\ldots,n-1$. We have $T_{i,0}=1$, $T_{n,k}=0$ for $k>0$, and
\[
 T_{i,k}=\operatorname{node}(i,T_{i+1,k},T_{i+1,k-1})
 \qquad(0\le i<n,\ 1\le k\le n).
\]
In the code, \file{target} starts with $T_{n,k}$, including the entry at
$k=0$. Each backwards iteration builds a fresh row from the previous
one. A sorted word with $s$ ones has a one at position $j$ precisely when
$s\ge n-j$. The program therefore compares wire $j$ to $T_{0,n-j}$.
Reversing the final row and omitting its constant entry at $k=0$
implements exactly this indexing.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Read a line as a layer and each token $i,j$ as one comparator. The program
checks the range, orientation and disjointness of the pairs, counts lines
and pairs, and evaluates each comparison. Disjointness makes this evaluation
equivalent to parallel execution. All four runs accept. Counting the
two constants and all nodes built while forming the targets, the numbers
of distinct identifiers allocated are
\[
 B_{35}=832\,561,\qquad B_{36}=1\,205\,749,\qquad
 B_{45}=1\,011\,254,\qquad B_{49}=287\,618.
\]
Acceptance requires equality of the whole vector of identifiers with
the threshold vector. Hence the output is sorted on every Boolean input.
Lemma~\ref{lem:01} gives the assertion for all linear orders.
\end{proof}

\clearpage
\section{Independent groups on 35, 36 and 45 wires}\label{sec:groups}

One way to extend a network by a wire is to enlarge a small group in
its first few layers. Keeping the other groups intact lets us test
candidate endings on a much smaller set of words. This also gives a
second exhaustive verification, independent of decision diagrams.

\head{Computing the image of a prefix.}
This time a set bit at $i$ means that wire $i$ carries a \emph{zero}.
A gate $(i,j)$ toggles both bits if bit $i$ is clear and bit $j$ is set.
In all other cases it leaves the mask alone. Start with the two masks
$0,2^i$ for each singleton $\{i\}$.

\begin{lemma}\label{lem:groups}
After any prefix, the reachable masks form the Cartesian product of the
reachable sets on the connected components of the graph of all comparisons
so far.
\end{lemma}
\begin{proof}
A component uses only its own inputs. Any choices of inputs realizing
specified local outputs can therefore be combined. To advance one layer,
join the old components linked by its edges. Within each new component
take all unions of one mask from each constituent, apply the layer and
discard duplicates. The independence just proved gives exactly the
reachable set at the next step.
\end{proof}

\head{The two 16-wire blocks.}
For 35 and 36 wires, layers 1--4 act on each of $2,\ldots,17$ and
$18,\ldots,33$ along the four coordinates of a binary address, from the
low bit up. Within a block identify a wire by the subset of coordinates
where its zero-based local index has a one. For each coordinate compare
addresses differing only in that coordinate. A gate puts the OR of the two mask bits on the zero side and
their AND on the one side. Each coordinate thus makes the set of marked
addresses downward closed in that direction. Later coordinates preserve
this property by monotonicity of OR and AND. Conversely every down-set
is fixed. Let $\mathcal B_k$ denote all down-sets on the $k$-cube.
The half with last bit one must be contained in the half with last bit
zero, giving the recurrence
\[
 \mathcal B_0=\{\varnothing,\{\varnothing\}\},\qquad
 \mathcal B_{k+1}\simeq\{(A,B)\in\mathcal B_k^2:B\subseteq A\}.
\]
The counts are $2,3,6,20,168$. The first three layers also sort
$\{0,1,34\}$ or $\{0,1,34,35\}$, contributing four or five choices.

\head{The 45-wire split.}
After five layers one component is
$\{0,5,7,8,11,12,14,15,21,23,24,34,36\}$. Its 72 masks combine with
7,581 masks on the other 32 wires. In layer 6 the gates $(0,1)$ and
$(36,44)$ connect the two parts. Table~\ref{tab:groups} gives results of
the computation in Lemma~\ref{lem:groups}. In each case the last set
is checked for equality with $\{2^r-1:0\le r\le n\}$, the sorted masks.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccrrr@{}}
\toprule
Wires & Cut after layer & Masks at the cut & One layer later & Final masks \\
\midrule
35 & 4 & $4\cdot168^2=112\,896$ & 30\,656 & 36\\
36 & 4 & $5\cdot168^2=141\,120$ & 38\,898 & 37\\
45 & 5 & $72\cdot7\,581=545\,832$ & 94\,260 & 46\\
\bottomrule
\end{tabular}
\caption{The largest product expanded for a single component in each run
occurs when processing the layer immediately after the indicated cut.}
\label{tab:groups}
\end{table}

In fact the final count alone would suffice. Every sorted word is fixed
by every comparator, so all $n+1$ sorted words are in the image. A final
count of $n+1$ leaves no room for any other word. Lemma~\ref{lem:01}
gives the three claims for arbitrary keys.

\clearpage
\section{Four columns on 49 wires}\label{sec:columns}

For 49 wires the construction relies on when particular outputs of a
smaller sorter become available. Write wire $4r+i$ as position $(r,i)$.
There are twelve complete rows of four and a final row containing only
wire 48 in column 0. First sort rows, then sort columns, then merge the
columns. The phases overlap in the actual network.

\head{Rows and columns.}
On each complete row use the three local layers
\[
 \{(0,2),(1,3)\},\qquad \{(0,1),(2,3)\},\qquad \{(1,2)\}.
\]
The first two determine the minimum and maximum. The third orders the
middle pair. Thus columns 0 and 3 can start in layer 3. The other two
start in layer 4. Each short column uses the 40-comparator, eight-layer
sorter on 12 wires in~\cite{List26}. Column 0 uses a 50-comparator,
nine-layer sorter. Its last wire is free after its sixth layer and its
last five wires are free after its eighth. The first merge gate $(3,48)$
can already run in layer 9, two layers before the last column gates. In particular the comparison
uses the minimum of column 3 and the maximum of column 0. Both values
have reached their final positions within their columns by layer 8.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=17pt,y=-16pt,inner sep=1pt,font=\small]
\foreach \t in {1,...,18} {
  \node[font=\footnotesize] at (\t,0) {\t};
  \draw[black!20,line width=.25pt] (\t,.55)--(\t,5.45);
}
\foreach \a/\b/\c/\name in {1/3/1/Rows,3/11/2/Column 0,
  4/11/3/{Columns 1 and 2},3/10/4/Column 3,9/18/5/Merge} {
  \node[anchor=east] at (0,\c) {\name};
  \draw[ink,line width=2.4pt,line cap=round] (\a,\c)--(\b,\c);
  \foreach \t in {\a,...,\b} {\fill[white] (\t,\c) circle (.68pt);}
}
\end{tikzpicture}
\caption{Occupied layers by phase. A column sorter can release individual
wires while other wires in that column still have comparisons to perform.}
\label{fig:timeline}
\end{figure}

\head{Reading the phases from the list.}
In Appendix~\ref{net:49} mark pairs in the same row in layers 1--3
as row gates, pairs congruent modulo 4 as column gates and the rest as
merge gates. The second checker finds 60 row gates, 170 column gates and 157 merge
gates.
On every wire it checks that the phases occur in this order. Consequently
sorting the gates stably by phase exchanges only disjoint gates and
preserves the network function. For each individual row and column the
checker evaluates every local Boolean input and checks the set of
sorted outputs. The largest local test has $2^{13}$ inputs.
To form the input set for the merge, it allows each full row any prefix
of zero to four zeros, and the last row either key. It sums the resulting
column counts and replaces each column by its sorted word.

\begin{lemma}\label{lem:heights}
Just before the merge in phase order the possible words correspond
bijectively to the $2\,275$ tuples of integer zero counts satisfying
\[
 13\ge h_0\ge h_1\ge h_2\ge h_3\ge0,\qquad h_1\le12.
\]
\end{lemma}
\begin{proof}
Sorted rows give the inequalities and sorted columns make the counts
determine the word. Conversely fill the first $h_i$ positions in column
$i$ with zeros and the rest with ones. Every row and column is already
sorted. For $h_0\le12$ there are $\binom{16}{4}$ weakly decreasing tuples,
and for $h_0=13$ another $\binom{15}{3}$, by combinations with repetition.
\end{proof}

\clearpage
\section{Merging by shifted comparisons}\label{sec:merge}

A step $(i,j,q)$ with $i<j$ and $q\ge0$ compares $(r+q,i)$ to $(r,j)$
for every $r$ for which both positions exist. Each comparator sends the
smaller key to the smaller \emph{wire number}. Thus for positive shifts
the smaller key goes to column $j$, and at shift zero it goes to $i$.

\begin{lemma}\label{lem:shift}
A step preserves sorted Boolean columns and exchanges keys at row $r$
precisely if
\[
 \begin{cases}
 h_j\le r<h_i-q,&q>0,\\
 h_i\le r<h_j,&q=0.
 \end{cases}
\]
For a nonempty interval the new heights are $(h_j+q,h_i-q)$ in columns
$i,j$. For an empty interval both heights stay fixed.
\end{lemma}
\begin{proof}
For $q>0$ an exchange requires a zero in column $i$ and a one in column
$j$. These are exactly the first stated rows. They transfer a suffix of
the zero run in $i$ to the end of the zero run in $j$. For $q=0$ the
roles reverse. The intervals lie in the array because the left column is
at least as long as the right and exceeds its length by at most one.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrr@{\hspace{2.5em}}rrrr@{}}
\toprule
Step & $(i,j,q)$ & Gates & Tuples & Step & $(i,j,q)$ & Gates & Tuples \\
\cmidrule(r){1-4}\cmidrule(l){5-8}
1 & $(0,3,12)$ & 1 & 2\,197 & 10 & $(1,2,2)$ & 10 & 377 \\
2 & $(2,3,0)$  & 1 & 2\,185 & 11 & $(2,3,0)$ & 11 & 302 \\
3 & $(1,2,0)$  & 1 & 2\,184 & 12 & $(0,1,0)$ & 10 & 197 \\
4 & $(0,3,8)$  & 5 & 1\,799 & 13 & $(2,3,1)$ & 11 & 161 \\
5 & $(0,2,4)$  & 9 & 1\,459 & 14 & $(0,1,1)$ & 12 & 114 \\
6 & $(1,3,4)$  & 8 & 1\,078 & 15 & $(0,2,1)$ & 12 & 102 \\
7 & $(0,3,2)$  & 11 & 924 & 16 & $(1,3,1)$ & 11 & 73 \\
8 & $(0,3,0)$  & 9 & 701 & 17 & $(0,3,1)$ & 12 & 61 \\
9 & $(1,2,0)$  & 12 & 512 & 18 & $(1,2,0)$ & 11 & 50 \\
\bottomrule
\end{tabular}
\caption{Logical merge steps in numerical order. We count gates that
exchange keys for some current tuple and distinct tuples after each step.}
\label{tab:shifts}
\end{table}

\head{From steps to layers.}
Starting from Lemma~\ref{lem:heights}, apply Lemma~\ref{lem:shift} to every
tuple at each step of Table~\ref{tab:shifts}, keeping the union of its
exchange intervals. Gates outside this union never exchange reachable
keys on Boolean inputs, so deleting them preserves every step by induction.
The checker tests each final tuple against
$h_i=\lfloor(z+3-i)/4\rfloor$, where $z=\sum_i h_i$.
These are exactly the column counts in a word with its first $z$ keys zero.

Visit the steps backwards. For each retained gate take the latest layer
at most 18 strictly before every already scheduled use of either endpoint.
Gates of one step are disjoint, so this preserves the order on each wire.
The checker matches all 157 gates to the printed layers and applies
the merge to the $2\,275$ words. After layers 9 through 18 it finds
\[
 2\,197,\ 2\,185,\ 1\,799,\ 1\,078,\ 672,\ 377,\ 197,\ 114,\ 73,\ 50
\]
distinct words, respectively. The final set equals the 50 sorted masks.
Together with Lemma~\ref{lem:01}, this gives a second proof for 49 wires.

\clearpage
\section{Construction choices and prior work}\label{sec:history}

Depth records often come from modifying a prefix and searching for a
completion. Ehlers and M\"uller~\cite{EM} gave a depth-10 network on 17
wires in 2015. Wang~\cite{Wang} combined prefixes on 16 and 12 wires and
completed a depth-13 network on 28 wires in 2025. Our constructions also
exploit small independent groups. The 49-wire case instead reduces the
extra input to a question about the spread of four counts.

\head{A dated comparison.}
Dobbelaere's list of February 15, 2022~\cite{List22} gives depths
$16,16,18,19$ in the order of Table~\ref{tab:main}. At these depths the
sizes were $226,233,328,379$. The December 12, 2026
revision~\cite{List26} gives the same depths at lower sizes. It credits
Justin Lyson with the 45-wire entry and Abdullah Baig with the 49-wire
entry. The latter removes one comparator from a 19-layer network of
Brian Pursley~\cite{Baig}. Each construction here trades extra gates
for one fewer layer relative to the December table.
The constructions give upper bounds on depth and size.

\head{Extending a small group.}
The 34-wire network of size 213 in~\cite{List23} uses five cube
directions on 32 wires and a separate pair. To reach 35 wires we enlarged
the pair to a sorted triple and sought a path for the extra key through
the later layers. An initial search kept the first six layers fixed.
Allowing changes from layer 5 onward made it possible to leave the
five-dimensional cube structure early. For example, in Appendix~\ref{net:35}
the two block maxima on wires 17 and 33 meet wires 0 and 1 separately in
layer 5. We used simulated annealing on the remaining matchings, testing
the words at the cut in Table~\ref{tab:groups}.

For 36 wires we reflected a 35-wire solution, reversing the wire order
and reorienting the comparisons. This preserves sorting by duality of
the key order. We enlarged the sorted triple to four and used the
additional minimum as the starting point for the next search.

For 45 wires the starting point was the 311-comparator network on
44 wires in~\cite{List23}. Its two groups of 32 and 12 wires meet
in layer 6. We replaced the smaller group by a 13-wire prefix, leaving
two endpoints available for the connecting gates. With six layers fixed
we optimized the last eleven on a sample, retaining counterexamples from
rechecks on the full set of 94,260 words. We then removed redundant
comparisons. The proof starts anew from each final list.

\head{Why the first three shifts suffice on the extra row.}
For 49 wires the initial spread $h_0-h_3$ exceeds 12 only when
$h_0=13$ and $h_3=0$. Precisely then step 1 transfers a zero to column 3.
Steps 2 and 3 move it as far left as needed to reach the first column
among 1 through 3 that was empty initially. For instance the three
comparisons send
\[
 (13,0,0,0)\ \longrightarrow\ (12,0,0,1)\
 \longrightarrow\ (12,0,1,0)\ \longrightarrow\ (12,1,0,0).
\]
If the spread was already at most 12, none of the three steps makes an
exchange. In either case the resulting tuple is weakly decreasing and has
spread at most 12.

Subtracting $a=\min_i h_i$ from all four heights now puts them in
$[0,12]$. In Lemma~\ref{lem:shift} the exchange test depends only on
$h_i-h_j$ and $q$, and the two updated heights decrease by the same $a$.
The target formula also commutes with this translation, since the number
of zeros decreases by $4a$. Thus the remaining steps face the same
numerical problem as on a full rectangle with twelve rows. Early
availability of wire 48 lets us fit this correction into the schedule
in Figure~\ref{fig:timeline}.

\clearpage
\section{Reproducibility and scope}\label{sec:replay}

\head{From the paper.}
Save Appendix~\ref{app:code} as \file{verify/bdd.py} and the lists in
Appendices~\ref{net:35}--\ref{net:49} as \file{35-15.net},
\file{36-15.net}, \file{45-17.net} and \file{49-18.net} under \file{data/}.
Copy the middle column, joining continuations so each numbered layer
occupies one line with a space between pairs. Diagrams read left to
right, with wire 0 at the top. Only dots are endpoints.

\head{From the accompanying files.}
Run \file{./verify.sh} in the project directory. It checks the SHA-256
manifest and compares the output of both programs with
\file{verify/expected.txt}. The individual commands are
\begin{verbatim}
    python3 -I -B verify/bdd.py
    python3 -I -B verify/images.py
\end{verbatim}
The second program reads the same data with a separate parser. It
implements the component and column checks of
Sections~\ref{sec:groups}--\ref{sec:merge}. Both use only the Python standard
library. The four illustrated lists come from the same data files.

\head{Cost and trust.}
Let $B$ be the total number of allocated nodes in one decision diagram
run and $m$ the number of gates. At a gate each nontrivial pair of
nodes is expanded at most once by memoization. The program clears the
pair cache between gates. It uses $O(m B^2+n^2)$ table operations and
$O(B^2+n)$ working entries in addition to the input. This counts
dictionary operations, without assuming a worst-case constant time for
hashing. The node count can grow exponentially with $n$.

In three runs on x86-64 Linux with CPython 3.12.3, median wall time
and maximum peak resident memory for all four lists were 9.21 seconds
and 499.1 MiB for decision diagrams, 1.61 seconds and 23.4 MiB for
reachable sets. The proofs rely on the checkers, interpreter and
execution environment. The search programs are unnecessary for replay.

\clearpage
\appendix
\section{Exhaustive checker in Python}\label{app:code}
\begingroup
\makeatletter
\let\origprocessline\verbatim@processline
\def\verbatim@processline{%
  \edef\currentline{\the\verbatim@line}%
  \ifx\currentline\@empty\vskip 2.1pt\else\origprocessline\fi}
\makeatother
\setlength{\topsep}{0pt}
\setlength{\partopsep}{0pt}
\setlength{\parskip}{0pt}
\fontsize{9.1pt}{9.1pt}\selectfont
\begin{verbatim}
"""Check the four layer lists with ordered binary decision diagrams."""
from pathlib import Path

CASES = [(35, 15, 234), (36, 15, 243), (45, 17, 343), (49, 18, 387)]
ORDER45 = [7,21,14,23,0,24,12,15,5,34,8,11,36,1,37,
           25,30,4,27,22,44,16,31,19,42,18,39,29,33,2,
           43,9,32,3,41,35,38,6,28,26,40,10,17,13,20]


def check(path, n, depth, size):
    order = ORDER45 if n == 45 else list(range(n))
    if sorted(order) != list(range(n)):
        raise ValueError("variable order")
    nodes = [(n, 0, 0), (n, 1, 1)]
    ids = {}

    def node(i, lo, hi):
        if lo == hi:
            return lo
        key = (i, lo, hi)
        if key not in ids:
            ids[key] = len(nodes)
            nodes.append(key)
        return ids[key]

    def compare(a, b):
        if a > b:
            a, b = b, a
        if a == b or a == 0:
            return a, b
        if a == 1:
            return b, 1
        if (a, b) not in memo:
            i, x, y = nodes[a]
            j, u, v = nodes[b]
            if i < j:
                u = v = b
            if j < i:
                x = y = a
            p, q = compare(x, u)
            r, s = compare(y, v)
            k = min(i, j)
            memo[a, b] = node(k, p, r), node(k, q, s)
        return memo[a, b]

    wires = [node(order.index(i), 0, 1) for i in range(n)]
    layers = path.read_text(encoding="ascii").splitlines()
    count = 0
    for row in layers:
        used = set()
        for token in row.split():
            i, j = map(int, token.split(","))
            if not 0 <= i < j < n or i in used or j in used:
                raise ValueError("illegal comparison")
            used.update((i, j))
            memo = {}
            wires[i], wires[j] = compare(wires[i], wires[j])
            count += 1
    if len(layers) != depth or count != size:
        raise ValueError("wrong depth or size")

    target = [1] + [0] * n
    for i in reversed(range(n)):
        target = [1] + [node(i, target[k], target[k-1])
                        for k in range(1, n+1)]
    if wires != target[:0:-1]:
        raise ValueError("wrong output function")
    print("BDD OK", n, depth, count, len(nodes))


if __name__ == "__main__":
    data = Path(__file__).resolve().parents[1] / "data"
    for n, d, m in CASES:
        check(data / f"{n}-{d}.net", n, d, m)
\end{verbatim}
\endgroup
\clearpage\section{35 wires, 15 layers, 234 comparators}\label{net:35}
\noindent\makebox[\linewidth][c]{%

}\par\vspace{10pt}
\begingroup\par\offinterlineskip
\hrule height .65pt\vskip 3pt
\hbox to \linewidth{\footnotesize\itshape Layer\hskip 6ptComparators in parallel\hfil Count}
\vskip 3pt\hrule height .34pt\vskip 3pt
\ttfamily\fontsize{8.22}{13.8}\selectfont
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 1}\hskip 9pt%
0,1 2,3 4,5 6,7 8,9 10,11 12,13 14,15 16,17 18,19 20,21 22,23 24,25 26,27 28,29 30,31 32,33\hfil\normalfont\footnotesize 17}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 2}\hskip 9pt%
1,34 2,4 3,5 6,8 7,9 10,12 11,13 14,16 15,17 18,20 19,21 22,24 23,25 26,28 27,29 30,32 31,33\hfil\normalfont\footnotesize 17}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 3}\hskip 9pt%
0,1 2,6 3,7 4,8 5,9 10,14 11,15 12,16 13,17 18,22 19,23 20,24 21,25 26,30 27,31 28,32 29,33\hfil\normalfont\footnotesize 17}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 4}\hskip 9pt%
2,10 3,11 4,12 5,13 6,14 7,15 8,16 9,17 18,26 19,27 20,28 21,29 22,30 23,31 24,32 25,33\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 5}\hskip 9pt%
0,17 1,33 2,18 3,19 4,20 5,21 6,22 7,23 8,24 9,25 10,26 11,27 12,28 13,29 14,30 15,31 16,32\hfil\normalfont\footnotesize 17}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 6}\hskip 9pt%
0,13 1,2 3,4 5,14 6,10 7,12 8,11 15,16 19,20 21,30 22,26 23,28 24,27 25,29 31,32 33,34\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 7}\hskip 9pt%
0,20 2,23 3,18 4,10 8,19 9,13 11,14 12,33 15,28 16,27 17,34 21,24 25,31 30,32\hfil\normalfont\footnotesize 14}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 8}\hskip 9pt%
0,22 2,10 5,12 6,8 7,11 9,26 13,27 14,21 15,20 16,18 17,19 23,30 24,28 25,33\hfil\normalfont\footnotesize 14}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 9}\hskip 9pt%
0,7 2,16 4,8 9,15 10,14 11,22 12,17 13,24 18,23 19,31 20,26 21,25 27,33 29,30\hfil\normalfont\footnotesize 14}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 10}\hskip 9pt%
0,6 3,4 5,8 7,16 9,11 10,12 13,17 14,15 18,22 19,29 20,21 23,26 24,25 27,28 31,33\hfil\normalfont\footnotesize 15}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 11}\hskip 9pt%
0,3 4,6 5,7 8,16 9,10 11,12 13,18 14,20 15,21 17,22 19,27 23,24 25,26 28,29 30,31\hfil\normalfont\footnotesize 15}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 12}\hskip 9pt%
2,6 5,9 7,10 8,11 12,16 13,14 15,18 17,20 19,23 21,22 24,28 25,27 26,29 30,32\hfil\normalfont\footnotesize 14}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 13}\hskip 9pt%
2,4 3,5 6,8 7,9 10,11 12,13 14,15 16,17 18,21 19,20 22,25 23,24 26,27 28,30 29,33 31,32\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 14}\hskip 9pt%
2,3 4,5 6,7 8,9 10,12 11,13 14,16 15,17 18,19 20,21 22,23 24,25 26,28 27,30 29,31 32,33\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 15}\hskip 9pt%
0,1 3,4 5,6 7,8 9,10 11,12 13,14 15,16 17,18 19,20 21,22 23,24 25,26 27,28 29,30 31,32\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\vskip 2pt\hrule height .65pt\endgroup
\clearpage\section{36 wires, 15 layers, 243 comparators}\label{net:36}
\noindent\makebox[\linewidth][c]{%

}\par\vspace{10pt}
\begingroup\par\offinterlineskip
\hrule height .65pt\vskip 3pt
\hbox to \linewidth{\footnotesize\itshape Layer\hskip 6ptComparators in parallel\hfil Count}
\vskip 3pt\hrule height .34pt\vskip 3pt
\ttfamily\fontsize{8.22}{13.8}\selectfont
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 1}\hskip 9pt%
0,1 2,3 4,5 6,7 8,9 10,11 12,13 14,15 16,17 18,19 20,21 22,23 24,25 26,27 28,29 30,31 32,33 34,35\hfil\normalfont\footnotesize 18}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 2}\hskip 9pt%
0,34 1,35 2,4 3,5 6,8 7,9 10,12 11,13 14,16 15,17 18,20 19,21 22,24 23,25 26,28 27,29 30,32 31,33\hfil\normalfont\footnotesize 18}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 3}\hskip 9pt%
1,34 2,6 3,7 4,8 5,9 10,14 11,15 12,16 13,17 18,22 19,23 20,24 21,25 26,30 27,31 28,32 29,33\hfil\normalfont\footnotesize 17}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 4}\hskip 9pt%
2,10 3,11 4,12 5,13 6,14 7,15 8,16 9,17 18,26 19,27 20,28 21,29 22,30 23,31 24,32 25,33\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 5}\hskip 9pt%
0,17 1,2 3,19 4,20 5,21 6,22 7,23 8,24 9,25 10,26 11,27 12,28 13,29 14,30 15,31 16,32 18,35 33,34\hfil\normalfont\footnotesize 18}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 6}\hskip 9pt%
0,9 1,18 2,33 3,4 5,14 6,10 7,12 8,11 15,16 17,34 19,20 21,30 22,35 23,28 24,27 25,29 31,32\hfil\normalfont\footnotesize 17}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 7}\hskip 9pt%
0,20 2,23 3,18 4,10 5,28 7,30 8,19 9,13 11,14 12,33 15,35 16,27 17,29 21,24 22,26 25,31\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 8}\hskip 9pt%
0,22 2,10 3,6 5,12 7,11 9,26 13,35 14,21 15,20 16,18 17,19 23,30 24,28 25,33 29,31\hfil\normalfont\footnotesize 15}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 9}\hskip 9pt%
0,7 2,16 4,8 5,6 9,15 10,14 11,22 12,17 13,24 18,23 19,33 20,26 21,25 27,29 28,35 30,32\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 10}\hskip 9pt%
2,3 4,5 6,8 7,16 9,11 10,12 13,17 14,21 15,20 18,22 19,28 23,25 24,26 27,30 29,35 31,33\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 11}\hskip 9pt%
0,3 6,10 7,9 8,12 11,16 13,18 14,15 17,21 19,23 20,22 24,27 25,30 26,28 31,32\hfil\normalfont\footnotesize 14}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 12}\hskip 9pt%
0,4 3,5 6,7 8,11 9,10 12,16 13,14 15,18 17,20 19,24 21,22 23,27 25,26 28,30 29,31 32,35\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 13}\hskip 9pt%
0,1 3,4 5,9 7,8 10,11 12,13 14,16 15,17 18,21 19,20 22,24 23,25 26,28 27,29 30,31 32,33\hfil\normalfont\footnotesize 16}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 14}\hskip 9pt%
1,2 4,6 5,7 8,9 10,12 11,13 14,15 16,17 18,19 20,21 22,23 24,25 26,27 28,29 33,35\hfil\normalfont\footnotesize 15}
\vskip 1.7pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 15}\hskip 9pt%
5,6 7,8 9,10 11,12 13,14 15,16 17,18 19,20 21,22 23,24 25,26 27,28 29,30 31,32 34,35\hfil\normalfont\footnotesize 15}
\vskip 1.7pt
\vskip 2pt\hrule height .65pt\endgroup
\clearpage\section{45 wires, 17 layers, 343 comparators}\label{net:45}
\noindent\makebox[\linewidth][c]{%

}\par\vspace{10pt}
\begingroup\par\offinterlineskip
\hrule height .65pt\vskip 3pt
\hbox to \linewidth{\footnotesize\itshape Layer\hskip 6ptComparators in parallel\hfil Count}
\vskip 3pt\hrule height .34pt\vskip 3pt
\ttfamily\fontsize{8.8}{9.1}\selectfont
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 1}\hskip 9pt%
0,24 1,37 2,43 3,41 4,27 5,34 6,28 7,21 8,11 9,32 10,17 12,15\hfil\normalfont\footnotesize 22}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
13,20 14,23 16,31 18,39 19,42 22,44 25,30 26,40 29,33 35,38\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 2}\hskip 9pt%
0,12 1,25 2,9 3,35 4,22 5,8 6,26 7,14 10,13 11,34 15,24 16,19\hfil\normalfont\footnotesize 22}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
17,20 18,29 21,23 27,44 28,40 30,37 31,42 32,43 33,39 38,41\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 3}\hskip 9pt%
0,5 1,4 2,3 6,10 7,15 8,14 9,35 12,23 13,26 16,18 17,28 19,29\hfil\normalfont\footnotesize 22}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
20,40 21,34 22,25 24,36 27,30 31,33 32,38 37,44 39,42 41,43\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 4}\hskip 9pt%
0,7 1,16 2,6 3,10 4,18 5,8 9,13 11,12 14,15 17,32 19,22 20,41\hfil\normalfont\footnotesize 22}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
21,24 25,29 26,35 27,31 28,38 30,33 34,36 37,39 40,43 42,44\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 5}\hskip 9pt%
1,2 3,4 5,21 6,16 7,11 8,24 9,19 10,18 12,14 13,22 15,34 17,27\hfil\normalfont\footnotesize 22}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
20,37 23,36 25,26 28,30 29,35 31,32 33,38 39,41 40,42 43,44\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 6}\hskip 9pt%
0,1 3,6 4,16 5,7 8,11 9,17 10,20 12,21 13,28 14,24 15,23 18,37\hfil\normalfont\footnotesize 21}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
19,27 22,30 25,31 26,32 29,33 35,38 36,44 39,40 41,42\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 7}\hskip 9pt%
1,41 2,31 3,17 4,33 5,26 7,8 10,13 11,21 12,27 14,15 18,22 19,40\hfil\normalfont\footnotesize 18}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
20,28 23,24 29,34 30,37 35,42 36,43\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 8}\hskip 9pt%
1,28 2,17 4,12 5,10 7,20 8,31 11,19 14,39 15,16 18,36 21,33 22,24\hfil\normalfont\footnotesize 17}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
23,26 27,41 30,35 32,37 34,40\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 9}\hskip 9pt%
1,17 2,4 3,5 6,8 7,9 10,11 12,15 13,21 14,25 16,32 18,23 19,30\hfil\normalfont\footnotesize 21}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
20,29 22,27 24,37 26,41 28,31 33,38 34,39 35,36 40,42\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 10}\hskip 9pt%
1,6 2,3 8,13 9,14 11,18 12,17 15,22 16,27 19,29 20,25 21,28 23,34\hfil\normalfont\footnotesize 18}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
24,32 26,30 31,33 35,39 36,40 41,43\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 11}\hskip 9pt%
1,3 4,8 5,7 6,12 10,20 11,14 13,17 15,21 16,31 18,25 19,23 22,28\hfil\normalfont\footnotesize 18}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
24,33 26,35 27,40 29,34 30,36 39,41\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 12}\hskip 9pt%
3,6 7,11 8,15 9,10 12,13 14,18 16,22 17,21 19,20 23,29 24,28 25,26\hfil\normalfont\footnotesize 19}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
27,31 30,39 32,38 33,40 34,35 36,41 42,43\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 13}\hskip 9pt%
0,2 3,5 4,7 6,9 8,12 10,11 13,15 14,19 16,17 18,20 21,22 23,25\hfil\normalfont\footnotesize 21}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
24,27 26,29 28,31 30,34 32,39 33,35 36,38 37,40 41,42\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 14}\hskip 9pt%
1,3 4,6 7,9 8,10 11,12 13,14 15,16 17,20 18,19 21,23 22,24 25,26\hfil\normalfont\footnotesize 20}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
27,28 29,30 31,34 32,33 35,39 36,37 38,42 40,41\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 15}\hskip 9pt%
1,2 5,6 7,8 9,11 10,13 12,14 15,18 16,19 17,21 20,23 22,25 24,26\hfil\normalfont\footnotesize 19}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
27,29 28,30 31,32 33,34 35,36 37,40 38,39\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 16}\hskip 9pt%
3,4 5,7 6,8 9,10 11,13 12,15 14,16 17,18 19,21 20,22 23,24 25,27\hfil\normalfont\footnotesize 20}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
26,28 29,31 30,32 33,35 34,36 37,38 39,40 41,42\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 17}\hskip 9pt%
2,3 4,5 6,7 8,9 10,11 12,13 14,15 16,17 18,19 20,21 22,23 24,25\hfil\normalfont\footnotesize 21}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
26,27 28,29 30,31 32,33 34,35 36,37 38,39 40,41 42,43\hfil\normalfont\footnotesize }
\vskip 1.25pt
\vskip 2pt\hrule height .65pt\endgroup
\clearpage\section{49 wires, 18 layers, 387 comparators}\label{net:49}
\noindent\makebox[\linewidth][c]{%

}\par\vspace{10pt}
\begingroup\par\offinterlineskip
\hrule height .65pt\vskip 3pt
\hbox to \linewidth{\footnotesize\itshape Layer\hskip 6ptComparators in parallel\hfil Count}
\vskip 3pt\hrule height .34pt\vskip 3pt
\ttfamily\fontsize{8.8}{9.1}\selectfont
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 1}\hskip 9pt%
0,2 1,3 4,6 5,7 8,10 9,11 12,14 13,15 16,18 17,19 20,22 21,23\hfil\normalfont\footnotesize 24}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
24,26 25,27 28,30 29,31 32,34 33,35 36,38 37,39 40,42 41,43 44,46 45,47\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 2}\hskip 9pt%
0,1 2,3 4,5 6,7 8,9 10,11 12,13 14,15 16,17 18,19 20,21 22,23\hfil\normalfont\footnotesize 24}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
24,25 26,27 28,29 30,31 32,33 34,35 36,37 38,39 40,41 42,43 44,45 46,47\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 3}\hskip 9pt%
0,4 1,2 3,35 5,6 7,31 8,12 9,10 11,27 13,14 15,47 16,20 17,18\hfil\normalfont\footnotesize 24}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
19,43 21,22 23,39 24,28 25,26 29,30 32,36 33,34 37,38 40,44 41,42 45,46\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 4}\hskip 9pt%
0,8 1,33 2,34 3,11 4,12 5,29 6,30 7,19 9,25 10,26 13,45 14,46\hfil\normalfont\footnotesize 24}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
15,23 16,24 17,41 18,42 20,44 21,37 22,38 27,35 28,36 31,43 32,40 39,47\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 5}\hskip 9pt%
1,9 2,10 3,7 4,48 5,17 6,18 8,44 11,39 12,28 13,21 14,22 16,32\hfil\normalfont\footnotesize 23}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
19,31 20,36 23,27 24,40 25,33 26,34 29,41 30,42 37,45 38,46 43,47\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 6}\hskip 9pt%
0,32 1,5 2,6 4,20 7,15 8,24 9,37 10,38 11,31 12,44 17,29 18,30\hfil\normalfont\footnotesize 20}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
19,39 21,25 22,26 28,36 35,43 40,48 41,45 42,46\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 7}\hskip 9pt%
0,16 3,7 4,8 5,13 6,14 9,29 10,30 11,15 12,40 17,37 18,38 19,23\hfil\normalfont\footnotesize 20}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
20,24 27,31 28,32 33,41 34,42 35,39 43,47 44,48\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 8}\hskip 9pt%
1,5 2,6 4,16 7,11 8,12 9,13 10,14 15,23 17,21 18,22 20,28 24,40\hfil\normalfont\footnotesize 22}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
25,29 26,30 27,35 32,44 33,37 34,38 36,48 39,43 41,45 42,46\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 9}\hskip 9pt%
3,48 5,9 6,10 8,16 11,19 12,20 13,21 14,22 15,27 23,35 24,28 25,33\hfil\normalfont\footnotesize 18}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
26,34 31,39 32,40 36,44 37,41 38,42\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 10}\hskip 9pt%
2,3 4,8 7,11 9,17 10,18 12,16 13,25 14,26 15,19 20,24 21,33 22,34\hfil\normalfont\footnotesize 19}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
23,27 28,32 29,37 30,38 31,35 36,40 39,43\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 11}\hskip 9pt%
0,4 1,2 3,32 5,9 6,10 7,36 8,12 11,40 13,17 14,18 15,44 16,20\hfil\normalfont\footnotesize 20}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
19,48 21,25 22,26 24,28 29,33 30,34 37,41 38,42\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 12}\hskip 9pt%
2,16 3,17 6,20 7,21 10,24 11,25 14,28 15,29 18,32 19,33 22,36 23,37\hfil\normalfont\footnotesize 17}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
26,40 27,41 30,44 31,45 34,48\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 13}\hskip 9pt%
1,2 3,8 5,6 7,12 9,10 11,16 13,14 15,20 17,18 19,24 21,22 23,28\hfil\normalfont\footnotesize 23}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
25,26 27,32 29,30 31,36 33,34 35,40 37,38 39,44 41,42 43,48 45,46\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 14}\hskip 9pt%
2,9 6,13 8,11 10,17 12,15 14,21 16,19 18,25 20,23 22,29 24,27 26,33\hfil\normalfont\footnotesize 19}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
28,31 30,37 32,35 34,41 36,39 38,45 40,43\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 15}\hskip 9pt%
2,3 6,7 8,9 10,11 12,13 14,15 16,17 18,19 20,21 22,23 24,25 26,27\hfil\normalfont\footnotesize 21}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
28,29 30,31 32,33 34,35 36,37 38,39 40,41 42,43 44,45\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 16}\hskip 9pt%
1,4 3,6 5,8 7,10 9,12 11,14 13,16 15,18 17,20 19,22 21,24 23,26\hfil\normalfont\footnotesize 23}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
25,28 27,30 29,32 31,34 33,36 35,38 37,40 39,42 41,44 43,46 45,48\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 17}\hskip 9pt%
2,4 3,5 6,8 7,9 10,12 11,13 14,16 15,17 18,20 19,21 22,24 23,25\hfil\normalfont\footnotesize 23}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
26,28 27,29 30,32 31,33 34,36 35,37 38,40 39,41 42,44 43,45 46,48\hfil\normalfont\footnotesize }
\vskip 1.25pt
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize 18}\hskip 9pt%
3,4 5,6 7,8 9,10 11,12 13,14 15,16 17,18 19,20 21,22 23,24 25,26\hfil\normalfont\footnotesize 23}
\hbox to \linewidth{\strut
\hbox to 16pt{\hfil\normalfont\footnotesize }\hskip 9pt%
\hskip 2em%
27,28 29,30 31,32 33,34 35,36 37,38 39,40 41,42 43,44 45,46 47,48\hfil\normalfont\footnotesize }
\vskip 1.25pt
\vskip 2pt\hrule height .65pt\endgroup

\end{document}